\pdftrailerid{}
\documentclass[11pt,letterpaper]{article}
\usepackage{amsmath,amsthm}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb,microtype,xcolor}
\usepackage[letterpaper,textwidth=6.24in,textheight=8.97in,headheight=14pt,headsep=17pt,footskip=28pt,top=1.06in]{geometry}
\definecolor{ink}{HTML}{114765}
\usepackage[bookmarksnumbered,colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdfauthor={Wentao Li},pdftitle={Stable metrics on separable reflexive Banach spaces with sharp distortion three},
 pdfsubject={Functional analysis and metric geometry},pdfkeywords={Kalton embedding problems, Stable metric, bi-Lipschitz embedding, reflexive Banach space, iterated limits}}
\newtheorem{main}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\U}{\mathcal U}
\newcommand{\V}{\mathcal V}
\newcommand{\B}{\mathcal B}
\newcommand{\I}{\overline{\mathbb N}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\ulim}{\lim_{i,\U}}
\newcommand{\vlim}{\lim_{j,\V}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\usepackage{booktabs}
\usepackage{bookmark}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage{needspace,fancyhdr}
\newcommand{\proofsrc}{https://github.com/VictorLiwentao/kalton-stable-embeddings/blob/9236081274b4a022cd24b4d7b760fcf7b04fc7d7}
\newcommand{\leandecl}[2]{\href{\proofsrc/Solution.lean\#L#1}{\texttt{#2}}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Stable metrics on separable reflexive\\[3pt]Banach spaces with sharp distortion three\par}
\vspace{10pt}
{\large Wentao Li\par}
\vspace{5pt}
{\small First draft December 25, 2026 \enspace$\cdot$\enspace Revised December 27, 2026\par}
\end{center}
\vspace{3pt}
\begin{abstract}
\noindent
For every separable reflexive Banach space $X$ we construct a stable
metric $D$ on $X$ satisfying $\|x-y\|/3\le D(x,y)\le\|x-y\|$.
The constant three is sharp even on the closed unit ball of real
$\ell_2$ with a suitable equivalent norm. This answers Kalton's
Problem 6.1 in the separable case and Problem 6.2 in full. We
discretize the dual formula for the norm in one variable and use
a single weak-star limit of norming functionals to control all
sufficiently fine levels. Both bounds are formalized in Lean 4.
\end{abstract}
\medskip
\section{Introduction}\label{intro}

Kalton \cite[Theorem~2.1]{K} proved that every stable metric space
admits a simultaneous coarse and uniform embedding into a reflexive
Banach space. He asked whether every reflexive Banach space embeds
coarsely or uniformly into a stable metric space, and whether at
least the closed unit ball of every separable reflexive space
admits a uniform embedding \cite[Problems~6.1 and~6.2]{K}.
For separable spaces we obtain a bi-Lipschitz embedding of the
whole space and determine the optimal universal distortion.

A metric space $(M,\delta)$ is \emph{stable} if, for all bounded
sequences $(x_i),(y_j)$ in $M$ and free ultrafilters $\U,\V$ on $\N$,
\begin{equation}\label{stable}
           \ulim\vlim\delta(x_i,y_j)=\vlim\ulim\delta(x_i,y_j).
\end{equation}
In other words, the order of taking the row and column limits of
the distance matrix is immaterial.
\begin{main}\label{main}
Let $X$ be a separable reflexive Banach space over $\R$ or $\mathbb C$.
There is a stable metric $D$ on the underlying set of $X$ such that
\begin{equation}\label{sandwich}
   \tfrac13\norm{x-y}\ \le D(x,y)\ \le \norm{x-y}
   \qquad (x,y\in X).
\end{equation}
The constant three is optimal. There is a real Banach space $X_0$
linearly isomorphic to $\ell_2$ such that every map $f$ from its
closed unit ball to a stable metric space $(M,\delta)$ satisfying
\[
  c\norm{x-y}_{X_0}\le\delta(f(x),f(y))\le C\norm{x-y}_{X_0}
  \qquad (x,y\in B_{X_0})
\]
with $c,C>0$ satisfies $3c\le C$.
\end{main}

The identity from $(X,\norm{\cdot})$ to $(X,D)$ has lower and upper controls $t/3$
and $t$ at every scale. It therefore gives both embeddings in
Problem~6.1 for separable $X$, and its restriction to $B_X$ answers
Problem~6.2. For a general separable metric space, it follows that
coarse embeddability into a reflexive Banach space is equivalent to
coarse embeddability into a stable space. The same holds for uniform
embeddings (Corollary~\ref{equiv}).

\subsection{Stability and translation invariance}
Krivine and Maurey \cite{KM} introduced stability for Banach spaces,
and Garling \cite{Garling} studied the metric formulation. The double
limit in \eqref{stable} has a functional interpretation. On a bounded
set the rows are evaluations of the functions
$y\mapsto\delta(x_i,y)$, the setting of Grothendieck's double limit
criterion for weak compactness \cite{Grothendieck}.

The freedom to change distances under translation is essential here.
On Tsirelson's space \cite{Tsi} there is no translation-invariant
stable metric uniformly equivalent to the norm distance. This follows
from the argument of Ben Yaacov, Berenstein and Ferri
\cite[proof of Theorem~4.2]{BBF} using Raynaud \cite[Th\'eor\`eme~4.1]{Raynaud}.
Our metric depends on the location of both points relative to a
fixed dense sequence in $X$. In particular, Theorem~\ref{main}
does not assert the existence of an equivalent stable norm.

There is also a restriction on the target. Braga and Swift
\cite[Corollary~1.6]{BS} showed that some separable reflexive spaces
admit no coarse embedding into any superstable Banach space.
In the direction from stable metric spaces to reflexive spaces,
Baudier and Lancien \cite[Theorem~3 and Corollary~5]{BL} strengthened
Kalton's theorem to nearly isometric embeddability into the class of
reflexive Banach spaces. For the converse questions see Baudier
\cite[Problem~3]{B} and Baudier and Lancien
\cite[Problems~31 and~32]{survey}.
\subsection{Why the number three occurs}\label{orders}
Consider first a single pair of bounded sequences in an arbitrary
metric space. Write $a$ and $b$ for the left and right sides of
\eqref{stable}. The triangle inequality alone gives $a\le3b$.
Indeed, for $\varepsilon>0$ the set
\[
 J=\{j:\{i:\delta(x_i,y_j)< b+\varepsilon\}\in\U\}
\]
belongs to $\V$. Fix $j_0\in J$. For $\U$-almost every $i$ we have
$\delta(x_i,y_{j_0})<b+\varepsilon$. For each such $i$ and each $j\in J$,
choose $i'$ in the intersection of the two $\U$-large sets for
$j_0$ and $j$. The path $x_i,y_{j_0},x_{i'},y_j$ has length less than $3(b+\varepsilon)$. Taking the $j$-limit first
and then the $i$-limit gives the assertion. Reversing the roles of
the sequences gives $b\le3a$.

The factor three is attained inside a reflexive space. In
Section~\ref{sharp} we construct sequences in $B_{X_0}$ with
$\norm{x_i-y_j}_{X_0}=3/2$ for $i<j$ and $1/2$ otherwise. Under a map
as in Theorem~\ref{main} the common iterated limit of the image
distances must be at least $3c/2$ and at most $C/2$. At optimal
distortion these two numbers coincide.

For one matrix the triangle inequality thus bounds the discrepancy
between the two orders. The upper bound in Theorem~\ref{main}
requires a single choice of distances that removes the discrepancy
in \emph{every} matrix and still satisfies all triangle inequalities.
It also gives the sharp factor three in the comparison of interlaced
limits in Corollary~\ref{cut}, for which Baudier, Schlumprecht and
Zs\'ak \cite[Theorem~13]{BSZ} proved a bound of five.
\subsection{The construction}\label{outline}
Write $d(x,y)=\norm{x-y}$. Our first objective is a comparison
$F(u,v)\le d(u,v)$ with the directed triangle inequality and
$F(u,0)=\norm u$. We require weak continuity in $v$ on bounded sets,
even after taking an ultralimit in $u$. The norm distance itself
already fails the first continuity test at $u=0$ in $\ell_2$,
where the unit vectors converge weakly to zero.

Suppose for a moment that $X$ has a monotone shrinking basis with
partial sum projections $P_n$. One can compare $u$ with
all initial segments of $v$ by considering $\inf_n\norm{u-P_nv}$.
The identity $P_nP_m=P_{\min(n,m)}$ and contractivity give
\[
 \norm{u-P_{\min(n,m)}w}
 \le \norm{u-P_nv}+\norm{v-P_mw}.
\]
A fixed $P_n$ takes weak convergence to norm convergence. If the
chosen indices tend to infinity, the shrinking assumption gives
$\norm{P_n^*h-h}\to0$ for each fixed functional $h$. Hence $(P_n^*h-h)(v_n)\to0$ even for varying $v_n$ in a bounded set.

For a general $X$ we work directly in the dual ball. We keep $h(u)$
in the dual formula for the distance and replace $h(v)$ by one of
finitely many evaluations at level $n$. Refining the covers gives
an analogue of the projection identity (Lemma~\ref{Ftriangle}).
Taking the infimum over levels defines $F$. The delicate point is
that the minimizing level can vary with $v$. Lemma~\ref{move} uses
one weak-star limit of norming functionals to control every level
beyond a fixed cutoff.

Even a stable $F$ can vanish on distinct points. Translating by $-z$
and taking the larger of the two orientations gives a pseudometric
$f_z$ with $f_y(x,y)=d(x,y)$. The supremum over $z$ would recover
$d$ and with it the original discrepancy. Instead we also allow a
route through $z$ at one third of the norm cost. Each finite list of
points then gives an interval of possible distances. After taking
either order of limits, the same intervals shrink to a point.

We prove this last assertion first, in Section~\ref{assembly}.
Sections~\ref{construction} and~\ref{limit} construct $F$ and complete
the upper bound. Section~\ref{sharp} proves optimality and derives
two consequences. Section~\ref{formal} identifies the Lean statements
for both parts of Theorem~\ref{main}.
\section{Constructing the metric from a directed comparison}\label{assembly}

We work over the reals. A complex reflexive Banach space remains reflexive
upon restriction of scalars, with unchanged distances, so the real result
suffices. Write $\ulim a_i$ for the limit of a bounded real sequence
along $\U$. A set of indices is $\U$-large if it belongs to $\U$.
For an $X$-valued sequence, weak convergence along $\U$ means convergence
of every scalar evaluation along $\U$. Each bounded sequence in $X$
has such a limit by weak compactness of closed balls.

We call a real kernel on $X\times X$ \emph{stable} if it is bounded on
bounded sets and satisfies \eqref{stable}. Continuous functions of
finitely many stable kernels are stable, since ultralimits on compact
sets commute with continuous maps. We shall use this observation for
minimum and maximum. Principal ultrafilters merely evaluate a sequence
at one index, so allowing them in \eqref{stable} makes no difference.

Kalton formulates stability using ordinary iterated limits whenever
both exist. In that case the sequences are bounded, by considering one
convergent row and one convergent column of distances, and
\eqref{stable} gives the required equality. Conversely, two distinct
iterated ultralimits would give unequal ordinary iterated limits on
a subarray. To see this, select rows and columns alternately, with
strictly increasing indices. At step $r$ choose a row whose row
ultralimit is within $1/r$ of the first answer and whose entries in
the earlier columns are within $1/r$ of their column ultralimits.
Choose a column by the symmetric rule, including the new row. Each
choice imposes finitely many large-set conditions. In the resulting
array every row and column converges to its original ultralimit, and
their limits converge in turn to the two proposed answers.

\subsection{A family of pseudometrics}
Suppose that a stable kernel $F:X\times X\to[0,\infty)$ satisfies
\begin{align}
 &F(u,v)\le \norm{u-v},\qquad F(u,0)=\norm{u},\label{directed}\\
 &F(u,w)\le F(u,v)+F(v,w), \label{tri}\\
 &\vlim F(u,v_j)=F(u,b)\quad
   \text{if $(v_j)$ is bounded and converges weakly to $b$ along $\V$.}
   \label{wcont}
\end{align}
Sections~\ref{construction} and~\ref{limit} construct $F$. For now the
important point is the order of the arguments in \eqref{wcont}. At a
weak limit of the second input we can use $F(u,0)=\norm u$ after a
translation. We therefore introduce, for each $z\in X$, the two kernels
\[
 f_z(x,y)=\max\{F(x-z,y-z),F(y-z,x-z)\},\qquad
 g_z(x,y)=\frac{\norm{x-z}+\norm{y-z}}{3}.
\]
The directed triangle inequality in the two orientations makes $f_z$
a pseudometric, and \eqref{directed} gives $f_z\le d$. Both kernels
are stable. For $f_z$ this follows from stability of $F$ and for $g_z$
from the separation of the two variables.

At $z=y$ the two values are $d(x,y)$ and $d(x,y)/3$, respectively.
Thus a lower threshold $f_z$ and an upper threshold $g_z$ may cross.
The following lemma shows that they must at least meet after taking
iterated limits and varying $z$. This is where the constant three
enters the construction.
\begin{lemma}[Comparison at the weak limits]\label{meet}
Let $(z_k)_{k\ge1}$ be dense in $X$. For bounded sequences $(x_i)$,
$(y_j)$ and ultrafilters $\U,\V$, put
\[
 p_k=\ulim\vlim f_{z_k}(x_i,y_j),\qquad
 q_k=\ulim\vlim g_{z_k}(x_i,y_j).
\]
The numbers $p_k,q_k$ are unchanged on reversing the two limits, and
\begin{equation}\label{cross}
                        \inf_k q_k\le\sup_k p_k .
\end{equation}
\end{lemma}

\begin{proof}
The first assertion follows from stability. Write $p(z),q(z)$ for
the same limits with $z$ in place of $z_k$. By \eqref{directed}
and \eqref{tri},
\begin{equation}\label{translation}
 |F(u,v)-F(u',v')|\le\norm{u-u'}+\norm{v-v'}.
\end{equation}
Indeed one can travel from $u$ to $v$ through $u'$ and $v'$ and
then interchange the primed and unprimed pairs. Thus $p$ and $q$
are Lipschitz in $z$ with constants $2$ and $2/3$, respectively.
Consequently any point of $X$ may be used to bound the extrema
in \eqref{cross}.

Let $a$ and $b$ be the weak limits of $(x_i)$ and $(y_j)$ along their
respective ultrafilters. Define
\[
 A=\ulim\norm{x_i-b},\qquad B=\vlim\norm{y_j-a},\qquad s=\norm{a-b}.
\]
At $z=b$ we can take the $j$-limit first. For each $i$,
\[
 \vlim f_b(x_i,y_j)\ \ge\ \vlim F(x_i-b,y_j-b)
                  =F(x_i-b,0)=\norm{x_i-b}.
\]
Hence $p(b)\ge A$. At $z=a$ we reverse the order of the limits and
use $F(y_j-a,x_i-a)$ to obtain $p(a)\ge B$. This is the point at
which we need stability of the directed comparison.

Set $M=\max\{A,B\}$. We have shown $M\le\sup_k p_k$. Weak lower
semicontinuity gives $s\le\min\{A,B\}$, so the three lengths $A,s,B$
are each at most $M$. The route from $x_i$ through $b$ and $a$ to
$y_j$ gives
\[
 \inf_k q_k\le q(b)
     =\frac{A+\vlim\norm{y_j-b}}{3}
     \le\frac{A+s+B}{3}
     \le M\le\sup_k p_k .
\]
Here the extra length $s$ accounts for the possibility that the two
weak limits differ.
\end{proof}

\subsection{Finite modifications and the limit}
For a fixed pair $x,y$ write
\[
 C_k(t)=\min\{g_{z_k}(x,y),\max\{f_{z_k}(x,y),t\}\},
 \qquad P_N=C_1\circ\cdots\circ C_N .
\]
When the two thresholds are in increasing order, $C_k$ projects the
line onto the interval between them. In the opposite case it is constant
with value $g_{z_k}(x,y)$. The order of composition matters. We keep
the first $N$ operations as the \emph{outer} operations when passing
to $N+1$. Thus the set of possible outputs can only shrink.

\begin{prop}\label{clip}
Under the hypotheses \eqref{directed}--\eqref{wcont} and stability of $F$,
the metrics
\begin{equation}\label{recursion}
               D_N(x,y)=P_N\big(d(x,y)/3\big)
\end{equation}
increase pointwise to a stable metric $D$ satisfying \eqref{sandwich}.
\end{prop}

\begin{proof}
\emph{One modification.}
Suppose that $d/3\le h\le d$ and $h$ is a metric. The pointwise
maximum $k=\max\{h,f_z\}$ is again such a metric. Write
$r(x)=\norm{x-z}/3$. Applying the upper threshold gives
\begin{equation}\label{hub}
                  h'(x,y)=\min\{k(x,y),r(x)+r(y)\}.
\end{equation}
Both entries dominate $d(x,y)/3$, and the first is at most $d(x,y)$.
To check the triangle inequality, consider a path from $x$ to $y$
through $w$. If both edges use $k$, its cost is at least $k(x,y)$.
If both use the second expression, it is at least $r(x)+r(y)$.
In the mixed case,
\[
                k(x,w)+r(w)+r(y)\ge r(x)+r(y)
\]
because $|r(x)-r(w)|\le d(x,w)/3\le k(x,w)$. The other mixed case
follows by symmetry. This proves the metric assertion by induction.

Every $C_k$ is nondecreasing and sends $d(x,y)/3$ to a value at least
$d(x,y)/3$. Since $P_{N+1}=P_N\circ C_{N+1}$, it follows that
$D_{N+1}\ge D_N$. The pointwise limit $D$ satisfies the triangle
inequality by passage to the limit and separates points by the lower
bound in \eqref{sandwich}.

\Needspace{7\baselineskip}
\smallskip\noindent\emph{An interval independent of the starting distance.}
Pointwise convergence alone says nothing about the interchange of the
two ultralimits. In fact \eqref{recursion} still involves the original
distance, whose stability we cannot assume. Instead consider the entire
image of $[0,\infty)$ under $P_N$. This is the closed interval
$[L_N,U_N]$ with
\[
       L_N=P_N(0),\qquad U_N=P_N\big(g_{z_N}(x,y)\big).
\]
The second formula holds because $C_N$ is constant on
$[g_{z_N}(x,y),\infty)$. Each endpoint is a finite expression in the
stable kernels $f_{z_k},g_{z_k}$. The intervals are nested and contain
every $D_m(x,y)$ with $m\ge N$, hence also $D(x,y)$.

For each endpoint separately, the two orders of limits agree. The
limiting endpoints may, however, be distinct for a fixed $N$. To see
how much room is left between them, temporarily
replace the thresholds by arbitrary nonnegative numbers $p_k,q_k$,
and denote the endpoints for these data by $L_N(p,q),U_N(p,q)$.
Then
\begin{equation}\label{gap}
 U_N(p,q)-L_N(p,q)
       =\Big(\min_{k\le N}q_k-\max_{k\le N}p_k\Big)_+ ,
 \qquad t_+=\max\{t,0\}.
\end{equation}
If some $p_k>q_k$, one map is constant and both sides vanish.
Otherwise each map is projection onto $[p_k,q_k]$. Two such projections
compose to projection onto the intersection when it is nonempty,
as one checks below, inside and above the intersection. For disjoint
intervals their composition is constant. Induction proves
\eqref{gap}, since once a composition is constant it remains so on
adjoining further maps at the right.

\smallskip\noindent\emph{Passing to the two orders of limits.}
Let $(x_i),(y_j)$ be bounded for $D$. They are bounded for $d$ since
$d\le3D$. For fixed $N$, apply each order of limits to
$L_N(x_i,y_j)\le D(x_i,y_j)\le U_N(x_i,y_j)$. In both orders the
endpoints become $L_N(p,q)$ and $U_N(p,q)$ for exactly the numbers
in Lemma~\ref{meet}. Thus, if $\alpha$ and $\beta$ are the two
iterated limits of $D(x_i,y_j)$, then
\[
 |\alpha-\beta|
 \le \Big(\min_{k\le N}q_k-\max_{k\le N}p_k\Big)_+
 \longrightarrow 0
\]
by \eqref{cross}. Only the endpoints have been passed through the two
limits. The conclusion follows without interchanging either limit with
the supremum over $N$.
\end{proof}

\subsection{When a finite stage already gives the distance}\label{finite}
For a fixed pair $x,y$, the distance can be read off from a finite
composition. Put
\[
 r_N(x,y)=\min_{k\le N}\min\{\norm{x-z_k},\norm{y-z_k}\}.
\]
We claim that
\begin{equation}\label{local-control}
 0\le D(x,y)-D_N(x,y)\le \tfrac23 r_N(x,y)
\end{equation}
and that $D_N(x,y)=D(x,y)$ whenever $r_N(x,y)<d(x,y)/4$.

Write $r=r_N(x,y)$ and $d=d(x,y)$. Interchanging the points if
necessary, take $k\le N$ with $\norm{y-z_k}=r$. The two thresholds
satisfy
\[
 \begin{aligned}
  g_{z_k}(x,y)&\le (d+2r)/3,\\
  f_{z_k}(x,y)&\ge F(x-z_k,0)-F(y-z_k,0)
                   =\norm{x-z_k}-r\ge d-2r.
 \end{aligned}
\]
Indeed the second line follows from \eqref{tri} and \eqref{directed}.
For any $m\ge N$ the input to $C_k$ in $D_m$ is at least $d/3$.
The output therefore lies in $[d/3,(d+2r)/3]$. The remaining maps
$C_{k-1},\ldots,C_1$ are $1$-Lipschitz, so $D_m-D_N\le2r/3$ at
this pair. Letting $m\to\infty$ proves \eqref{local-control}.
If $4r<d$, then $d-2r>(d+2r)/3$. Thus $C_k$ is constant and
every longer composition gives the same distance.

By compactness, $r_N\to0$ uniformly on compact sets of pairs.
There $D_N\to D$ uniformly, with eventual equality on compact
sets disjoint from the diagonal. On a bounded array, however,
the stage of equality can depend on both indices. For example,
the arrays $a_N(i,j)=\mathbf 1_{\{i<j\le N\}}$ have both iterated
limits zero. Every entry stabilizes, yet the limiting array has
row limits one and column limits zero. This explains the use of a
common finite list in \eqref{gap}.
\section{Finite covers of the dual ball}\label{construction}

\subsection{Choosing the representatives}
Let $K=B_{X^*}$ with the weak-star topology. By Banach--Alaoglu and
separability of $X$, the space $K$ is compact and metrizable. Fix a
compatible metric $\rho$. The dual ball is also norm separable. Indeed,
reflexivity identifies the weak and weak-star topologies on $K$.
Choose a countable weakly dense subset of $K$. The norm closure of
its rational convex hull is convex and hence weakly closed by separation,
so it equals $K$.

The two variables in the proof require different approximations.
Small $\rho$-diameter controls evaluation at a fixed vector. To
control evaluation on a bounded sequence we will need approximation
in dual norm. In infinite dimension $K$ admits no finite cover by
sets of arbitrarily small norm diameter. The following pointwise
version suffices, provided it holds for \emph{every} cell through
a fixed functional, including cells from unrelated branches.
\begin{lemma}[Dual representatives]\label{cells}
There are finite covers $\B_n$, $n\ge0$, of $K$ by nonempty weak-star
compact cells, each with a representative $h_C\in C$, with the following
properties.
\begin{enumerate}
\item Each cell is covered by its children in the next level. The
children are contained in their parent and at least one child retains
the parent's representative.
\item The maximum of $\diam_\rho C$ over $C\in\B_n$ tends to zero.
\item For each $h\in K$,
\[
       \max\{\norm{h_C-h}:C\in\B_n,\ h\in C\}\longrightarrow0.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Choose a sequence $(B_j)_{j\ge0}$ of closed norm balls in $X^*$
such that each $h\in K$ belongs to balls of arbitrarily small
diameter. For example, take centers in a countable norm-dense
subset of $K$ and positive rational radii. Each $B_j$ is weak-star
closed, since membership is a family of closed inequalities on
evaluations at vectors in the unit ball of $X$.

For a nonempty cell $C$ at level $n$, ask that its representative
belong to every ball among $B_0,\ldots,B_{n-1}$ that meets $C$. These requirements
may be incompatible. We therefore take the largest $m\le n$ for which
\[
    C\cap\bigcap_{\substack{0\le j<m\\ B_j\cap C\ne\varnothing}} B_j
      \ne\varnothing ,
\]
and choose $h_C$ in this intersection. The choice $m=0$ is always
available.

Start with $\B_0=\{K\}$. For $n\ge1$ cover each parent by finitely
many nonempty compact subsets of $\rho$-diameter at most $2^{-n}$.
Add as one more child the singleton consisting of the parent's
representative. We index cells by their positions in the construction,
so repeated subsets may carry different representatives. This gives
(1) and (2).

Fix $h\in K$ and $\varepsilon>0$. Choose $J$ with $h\in B_J$ and
$\diam_{\|\cdot\|}B_J<\varepsilon$. The set
\[
    W=K\setminus\bigcup_{\substack{0\le j\le J\\ h\notin B_j}}B_j
\]
is a relative weak-star neighborhood of $h$. For all sufficiently
large $n>J$, every cell $C\in\B_n$ containing $h$ lies in $W$.
Consequently every ball among $B_0,\ldots,B_J$ that meets $C$
contains $h$. The point $h$ itself witnesses consistency through
index $J$. Hence $h_C\in B_J$ and $\norm{h_C-h}<\varepsilon$ for
all such cells at once.
\end{proof}
\subsection{Discretizing one variable}
Let $\I=\N\cup\{\infty\}$, with $\N=\{0,1,\ldots\}$ and $\infty$
larger than every integer. For $u,v\in X$ define
\begin{align}
 E_n(u,v)&=\max_{C\in\B_n}\ \max_{h\in C}
                   |h(u)-h_C(v)|\qquad(n<\infty),\label{test}\\
 E_\infty(u,v)&=\norm{u-v},\qquad
 F(u,v)=\min_{n\in\I} E_n(u,v).\label{F}
\end{align}
The maximum in \eqref{test} exists by compactness. The asymmetry is
deliberate. We retain every functional on the first variable, so
$E_n(u,0)=\norm u$ by the dual formula for the norm. On the second
variable only the finitely many representatives are evaluated, which
will permit passage to weak limits at each finite level.

To justify the minimum, compare \eqref{test} with
$\norm{u-v}=\max_{h\in K}|h(u)-h(v)|$. Since the cells cover $K$,
\begin{equation}\label{uniform}
 \sup_{u\in X}|E_n(u,v)-E_\infty(u,v)|
 \le\max_{C\in\B_n}\max_{h\in C}|(h-h_C)(v)|\longrightarrow0
 \quad\text{for each fixed }v .
\end{equation}
Indeed the evaluation $h\mapsto h(v)$ is uniformly continuous on
$(K,\rho)$. Thus the sequence in \eqref{F} contains its limit as the
term at $\infty$, so its minimum exists. In particular $F\le d$ and
$F(u,0)=\norm u$, proving \eqref{directed}.

\begin{lemma}[Composition of levels]\label{Ftriangle}
For all $n,m\in\I$ and $u,v,w\in X$,
\[
          E_{\min(n,m)}(u,w)\le E_n(u,v)+E_m(v,w).
\]
Consequently $F$ satisfies \eqref{tri}.
\end{lemma}

\begin{proof}
To estimate $|h(u)-h_C(w)|$ we must insert an evaluation of $v$.
The functional used at $v$ must be a representative at level $n$
and an admissible test in the appropriate cell at level $m$.
Which functional to choose depends on the order of the two levels.

If $n\le m<\infty$, fix $C\in\B_n$ and $h\in C$. Follow children
that \emph{retain the representative} until level $m$. Testing at
$h_C$ in the resulting cell gives $|h_C(v)-h_C(w)|\le E_m(v,w)$.
Hence
\[
 |h(u)-h_C(w)|\le |h(u)-h_C(v)|+|h_C(v)-h_C(w)|
                 \le E_n(u,v)+E_m(v,w).
\]

If $m<n<\infty$, fix $C\in\B_m$ and $h\in C$. This time follow
children that \emph{contain $h$} to obtain a cell $A\in\B_n$. Its
representative $h_A$ belongs to $C$, so it is available as a test
functional at the coarser level $m$. This gives
\[
 |h(u)-h_C(w)|\le |h(u)-h_A(v)|+|h_A(v)-h_C(w)|
                 \le E_n(u,v)+E_m(v,w).
\]
Taking maxima proves the finite cases. The cases with an infinite
index follow from \eqref{uniform} by letting the corresponding indices
tend to infinity. Finally choose $n,m$ minimizing the two terms on
the right. The left side dominates $F(u,w)$.
\end{proof}

\section{When the minimizing level moves}\label{limit}

Fix a bounded sequence $(u_i)$ in $X$ and an ultrafilter $\U$. Set
\[
 T_n(v)=\ulim E_n(u_i,v)\quad(n\in\I),\qquad
 T(v)=\ulim F(u_i,v).
\]
All the quantities inside the limits lie between zero and
$\norm{u_i}+\norm v$. We want to show that $T(v_j)$ tends to $T(b)$
whenever a bounded sequence $(v_j)$ has weak limit $b$ along $\V$.
This will compare the two orders of limits in a single argument.

\Needspace{12\baselineskip}
\subsection{Truncation at a fixed vector}
For each fixed $v$, we claim that
\begin{equation}\label{min}
            T(v)=\min_{n\in\I}T_n(v)=\inf_{n<\infty}T_n(v).
\end{equation}
The first equality needs justification because an ultralimit need not
commute with an infinite infimum. Keep just the levels $0,\ldots,N$
and $\infty$. The error in the minimum defining $F(u_i,v)$ is at most
\[
             \sup_{n>N,\ n<\infty}\ \sup_{u\in X}
                          |E_n(u,v)-E_\infty(u,v)| .
\]
This bound tends to zero by \eqref{uniform} and is independent of $i$.
The truncated minimum commutes with the ultralimit. Letting $N$ tend
to infinity and using $T_n(v)\to T_\infty(v)$ proves \eqref{min}.

\subsection{A uniform lower bound at the moving minimum}
The truncation in \eqref{min} depends on $v$. When $v=v_j$ varies,
the minimizing index can escape every fixed finite set. For example,
$a_{nj}=\mathbf 1_{\{n\ne j\}}$ tends to one as $j\to\infty$ for
each $n$, while $\min_n a_{nj}=0$ for every $j$. We need a lower
bound that holds simultaneously for all large $n$.

\begin{lemma}[Moving levels]\label{move}
If $(v_j)$ is bounded in $X$ and converges weakly to $b$ along $\V$,
then $\vlim T(v_j)=T(b)$.
\end{lemma}

\begin{proof}
For every fixed finite $n$, the finitely many evaluations at level
$n$ give
\begin{equation}\label{fixed}
 |T_n(v_j)-T_n(b)|\le\max_{C\in\B_n}|h_C(v_j-b)|
                         \longrightarrow_{\V}0 .
\end{equation}
The inequality holds before taking the $i$-limit, by \eqref{test}.
Since $T(v_j)\le T_n(v_j)$ for each such $n$, we obtain
$\vlim T(v_j)\le\inf_{n<\infty}T_n(b)=T(b)$.

For the reverse inequality we first prove that there exist $h\in K$
and $k_n\in K$ with $\norm{k_n-h}\to0$ such that
\begin{equation}\label{support}
   T_n(v)\ge T_\infty(b)+h(b)-k_n(v)
              \qquad (v\in X,\ n\in\I),
\end{equation}
where $k_\infty=h$. The important point is that $h$ depends only on
$b$, $(u_i)$ and $\U$. We may choose it before seeing either the
vector $v$ or the minimizing level.

Choose $h_i\in K$ norming $u_i-b$ and let $h$ be their weak-star
limit along $\U$. At each finite level $n$ there is a cell $C_n$
such that $\{i:h_i\in C_n\}\in\U$, since the cells cover $K$ and
are finite in number. Closedness gives $h\in C_n$. Thus
$k_n=h_{C_n}$ tends to $h$ in dual norm by Lemma~\ref{cells}(3),
even though no nesting was imposed on the chosen cells.

For this $n$ and $\U$-almost every $i$, we can test $E_n$ at $h_i$
in $C_n$. For every $v$,
\[
 E_n(u_i,v)\ge |h_i(u_i)-k_n(v)|
        \ge \norm{u_i-b}+h_i(b)-k_n(v).
\]
Taking the $i$-limit proves \eqref{support}. At infinity use
$\norm{u_i-v}\ge h_i(u_i-v)$ and take the same limit. The large
set used for a finite level may depend on $n$. After taking the $i$-limit, \eqref{support} holds for all $n$ without a countable
intersection of large sets.

Weak-star convergence alone would be insufficient. The coordinate functionals
$e_n^*$ of $\ell_2$ converge weak-star to zero, but $e_n^*(e_n)=1$
even along the weakly null sequence $(e_n)$. Here, writing
$R=\sup_j\norm{v_j}$, we have the uniform bound
$|(k_n-h)(v_j)|\le R\norm{k_n-h}$. Using this in \eqref{support}
and $T_\infty(b)\ge T(b)$ gives
\begin{equation}\label{tail}
 \inf_{n\ge N} T_n(v_j)
       \ge T(b)-|h(v_j-b)|-R\sup_{n\ge N}\norm{k_n-h}.
\end{equation}
Given $\varepsilon>0$, first choose $N$ so that the last term is
less than $\varepsilon/2$. Then choose a $\V$-large set of $j$ on
which the preceding term is less than $\varepsilon/2$, using weak
convergence at the single functional $h$.

For the remaining finitely many $n<N$, \eqref{fixed} and
$T_n(b)\ge T(b)$ give $T_n(v_j)\ge T(b)-\varepsilon$ on a common
$\V$-large set. Intersecting the two sets proves the same bound for
the minimum in \eqref{min}, as required.
\end{proof}
\begin{proof}[Proof of the embedding in Theorem~\ref{main}]
First take the constant sequence $u_i=u$ in Lemma~\ref{move}. We
obtain precisely \eqref{wcont}. For arbitrary bounded sequences
$(u_i),(v_j)$, let $b$ be the weak limit of $(v_j)$ along $\V$,
which exists by reflexivity. Using \eqref{wcont} in the first step
and Lemma~\ref{move} for the general sequence in the third gives
\[
 \ulim\vlim F(u_i,v_j)
     =\ulim F(u_i,b)
     =T(b)
     =\vlim T(v_j)
     =\vlim\ulim F(u_i,v_j).
\]
This proves stability of $F$. Together with \eqref{directed} and
Lemma~\ref{Ftriangle} it verifies all the hypotheses of
Proposition~\ref{clip}.
\end{proof}

\section{Sharpness and consequences}\label{sharp}

\subsection{Encoding the order of two indices}
To force distortion three it suffices to realize the upper and lower
triangles of the distance matrix in Figure~\ref{fig:orders}. An elementary
way to encode $i<j$ is to test every ordered pair $k<\ell$ for the two
equalities $k=i$ and $\ell=j$. We want a linear functional whose absolute
value is the same for zero and one match, and three times as large for
two matches. Starting at $-1$ and adding $2$ for each match gives exactly
these values.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=8.5mm,y=-5.6mm,>=Stealth,font=\small]
 \node[anchor=east] at (-.55,-1) {$i\mathbin{\backslash} j$};
 \foreach \i in {0,...,4}{
   \node[text=ink] at (\i,-1) {$\i$};
   \node[text=ink] at (-1,\i) {$\i$};
   \foreach \j in {0,...,4}{
    \ifnum\i<\j
     \fill[ink!10] (\j-.5,\i-.5) rectangle (\j+.5,\i+.5);
     \node[text=ink] at (\j,\i) {$3/2$};
    \else
     \node at (\j,\i) {$1/2$};
    \fi
   }
   \node at (5,\i) {$\cdots$};
   \node at (\i,5) {$\vdots$};
 }
 \node at (5,5) {$\ddots$};
 \draw[ink!65] (-.55,-.55) -- (5.45,-.55);
 \draw[ink!65] (-.55,-.55) -- (-.55,5.45);
 \draw[ink,->] (5.55,1) -- (7.6,1) node[midway,above] {$j\to\infty$};
 \node[anchor=west] at (7.6,1) {$3/2$};
 \draw[ink,->] (1,5.6) -- (1,7.15) node[midway,right] {$i\to\infty$};
 \node at (1,7.8) {$1/2$};
\end{tikzpicture}
\caption{Distances $\norm{x_i-y_j}_*$ in the unit ball. Each row is
eventually constant at $3/2$ and each column at $1/2$.}
\label{fig:orders}
\end{figure}

\Needspace{8\baselineskip}
\begin{proof}[Proof of sharpness in Theorem~\ref{main}]
On $H=\ell_2(\N;\R)$ use the equivalent norm
\[
 \norm z_*=\max\left\{\norm z_2,\,
                 3\sup_{k<\ell}|z_0+2z_{2k+1}-2z_{2\ell+2}|\right\}.
\]
The second term is a supremum of absolute values of linear functionals.
Each coefficient vector, including the factor three, has Hilbert norm
$3\sqrt{1+4+4}=9$. Hence $\norm z_2\le\norm z_*\le9\norm z_2$. Thus $X_0=(H,\norm{\cdot}_*)$ is a separable
reflexive Banach space. Let $(e_r)_{r\ge0}$ be the coordinate vectors
and put
\[
                 x_i=\frac{e_{2i+1}-e_0}{6},
        \qquad   y_j=\frac{e_{2j+2}}{6}.
\]
The tests on $x_i$ have absolute value $1/2$ after multiplication
by three, and those on $y_j$ have absolute value at most one.
Their Hilbert norms are $\sqrt2/6$ and $1/6$, so both sequences lie
in the closed unit ball of $X_0$.

For $x_i-y_j$ the signed test, including the factor three, is
\[
              \tfrac12\big(-1+2\mathbf 1_{\{k=i\}}
                                 +2\mathbf 1_{\{\ell=j\}}\big).
\]
Its absolute value is $3/2$ exactly when both indices match, and
$1/2$ otherwise. A simultaneous match is allowed exactly when $i<j$.
Since $\norm{x_i-y_j}_2=\sqrt3/6<1/2$, we obtain
\begin{equation}\label{halfgraph}
       \norm{x_i-y_j}_*=\begin{cases}
                3/2 & i<j,\\
                1/2 & i\ge j.
              \end{cases}
\end{equation}

Now let $f$ be any map as in Theorem~\ref{main}. Its image has diameter
at most $2C$. For two free ultrafilters the two iterated limits of
$\delta(f(x_i),f(y_j))$ therefore have a common value $L$. Taking
the $j$-limit first gives $L\ge3c/2$, since $j>i$ for all but finitely
many $j$ at each fixed $i$. Taking the $i$-limit first gives $L\le C/2$.
It follows that $3c\le C$.
\end{proof}

\subsection{Embeddings of separable metric spaces}
Kalton's theorem gives one direction of the following equivalence.
In the other direction one must account for a coarse map whose image
need not be separable.

\begin{cor}\label{equiv}
A separable metric space embeds coarsely into a stable metric space
if and only if it embeds coarsely into a reflexive Banach space.
The equivalence also holds for uniform embeddings and for embeddings
that are simultaneously coarse and uniform.
\end{cor}

\begin{proof}
An embedding into a stable space may be followed by Kalton's simultaneous
coarse and uniform embedding \cite[Theorem~2.1]{K}. Conversely, suppose
$f:M\to X$ is an embedding of the indicated kind into a reflexive
Banach space. If $f$ is uniformly continuous, the closed linear span
of $f(M)$ is separable and reflexive. Theorem~\ref{main} supplies
a bi-Lipschitz change of metric on this span, preserving both kinds of
control.

For a coarse embedding, take nondecreasing lower and upper control
functions $\rho,\omega$ with $\rho(t)\to\infty$. Choose a countable
$1$-net in $M$ and send each $x$ to a point $p(x)$ of the net within
distance one. The two input distances before and after applying $p$
differ by at most two. Thus $f\circ p$ has controls
$\rho((t-2)_+)$ and $\omega(t+2)$ and has countable image. We can
again apply Theorem~\ref{main} on the closed span of that image.
\end{proof}

\subsection{Interlacing two lists of variables}
Write $[\N]^r$ for the increasing $r$-tuples of natural numbers.
Fix positive integers $\ell,m$ with $k=\ell+m$, bounded maps
$f:[\N]^\ell\to X$, $g:[\N]^m\to X$, and a free ultrafilter $\U$.
A cut $P\subset\{1,\ldots,k\}$ of size $\ell$ assigns the positions
in $P$ to $f$ and the remaining positions to $g$, preserving the order
within each list. For a metric $e$ bounded on the union of the ranges
write
\[
 L_P(e)=\lim_{n_1,\U}\cdots\lim_{n_k,\U}
                   e\big(f(n_P),g(n_{P^c})\big),
 \qquad n_P=(n_i:i\in P).
\]
Only increasing tuples matter, since at each step the indices exceeding
all previously fixed ones form a cofinite set.

\begin{cor}\label{cut}
Every reflexive Banach space is $3$-cut-stable. That is, for the
norm distance $d$ and any two cuts $P,Q$ as above, $L_P(d)\le3L_Q(d)$.
The universal constant is sharp.
\end{cor}

\begin{proof}
We use the iterated-limit characterization of cut stability
\cite[Proposition~2(i)]{BSZ}.
Even when $X$ is nonseparable, the two ranges are countable and
their closed span is separable and reflexive. On this span take the
metric $D$ of Theorem~\ref{main}. The maps are still bounded, and
stability gives $L_P(D)=L_Q(D)$ by \cite[Theorem~1(iii)]{BSZ}.
Applying \eqref{sandwich} on the two sides gives
\[
               L_P(d)\le3L_P(D)=3L_Q(D)\le3L_Q(d).
\]
This also gives the formulation on infinite subsets in
\cite[Proposition~11.2.12(ii) and Definition~11.2.13]{survey}.
For an infinite $L\subset\N$ choose $\U$ containing $L$. Each limit
lies between the infimum and supremum for the corresponding cut on
$[L]^k$, so the infimum for $P$ is at most three times the supremum
for $Q$.

For $\ell=m=1$, take $f(i)=x_i$, $g(j)=y_j$ from \eqref{halfgraph}.
The cuts $\{1\}$ and $\{2\}$ give $3/2$ and $1/2$ respectively.
\end{proof}

The countability argument in Corollary~\ref{cut} can be applied afresh
to each pair of maps. It gives no single stable metric on a general
nonseparable reflexive space. The argument for Theorem~\ref{main} uses separability
both in choosing a dense sequence in Section~\ref{assembly} and
in constructing the dual covers in Section~\ref{construction}.

\section{Formal verification}\label{formal}
Both assertions of Theorem~\ref{main} are formalized in Lean~4.
The public declarations in \href{\proofsrc/Solution.lean}{\texttt{Solution.lean}}
are consequences of
\href{\proofsrc/Kalton/Scalars.lean\#L42}{\texttt{Kalton.embedding}} and
\href{\proofsrc/Kalton/Sharp.lean\#L159}{\texttt{Kalton.optimal}}.
The following links refer to the same revision of the proof throughout.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Result & Lean declaration\\
\midrule
Theorem~\ref{main}, upper bound on the whole space &
\leandecl{22}{stable\_embedding}\\
Theorem~\ref{main}, lower bound on the unit ball &
\leandecl{37}{sharp\_distortion}\\
\midrule
Comparison of the two limits (Proposition~\ref{clip}) &
 \href{\proofsrc/Kalton/Clamp.lean\#L80}{\texttt{Locked.separate}}\\
Stability of the resulting metric &
 \href{\proofsrc/Kalton/Assemble.lean\#L211}{\texttt{dist\_stable}}\\
Convergence in dual norm (Lemma~\ref{cells}) &
 \href{\proofsrc/Kalton/Cells.lean\#L267}{\texttt{rep\_norm}}\\
Uniform lower estimate \eqref{tail} &
 \href{\proofsrc/Kalton/Moving.lean\#L122}{\texttt{support\_tail}}\\
Weak continuity of the minimum (Lemma~\ref{move}) &
 \href{\proofsrc/Kalton/Moving.lean\#L145}{\texttt{moving\_level}}\\
Obstruction from the two triangles in \eqref{halfgraph} &
 \href{\proofsrc/Kalton/Sharp.lean\#L108}{\texttt{obstruction}}\\
\bottomrule
\end{tabular}
\end{center}

\subsection{The two formal statements}
The embedding theorem takes a separable real or complex normed space
whose canonical map to its bidual is onto. It gives a bijection onto
a stable metric space with the bounds in \eqref{sandwich}. Pulling
back the target metric gives $D$ on $X$. The formal theorem includes
coarse and uniform control on $X$ and a uniform embedding of $B_X$.

The sharpness theorem fixes one real space $X_0$ before quantifying
over the target and the map on $B_{X_0}$. Lean realizes $X_0$ as the
graph of the coordinate tests in Section~\ref{sharp} inside
$\ell_2\times\ell_\infty$, with zero entries for $k\ge\ell$. The
maximum norm on the product induces $\norm{\cdot}_*$. For the
obstruction, only a lower bound above the diagonal of \eqref{halfgraph}
and an upper bound on and below it are needed.

\subsection{Comparison of the arguments}
To refine a cell the code uses a finite cover by slabs of the form
$|h(z)-a|\le1$, taking successive $z$ from a dense sequence in $X$.
Even with this fixed width, the oscillation at each $v$ tends to
zero. Indeed, for $h,k\in K$ in the same slab and $t>0$,
\[
 |(h-k)(v)|\le \frac{2+2\norm{z-tv}}{t}.
\]
For any large $t$, some $z$ satisfies $\norm{z-tv}<1$, and the estimate
persists for every descendant. The representatives are then chosen
as in Lemma~\ref{cells}.

In Section~\ref{limit} the code takes the infimum over
finite levels in \eqref{min} and uses $T(b)$ in place of the larger
$T_\infty(b)$ in \eqref{support}. This gives exactly the lower
estimate needed in \eqref{tail}.

In Proposition~\ref{clip} the code proves uniqueness by fixed points.
Every $P_N$ is a projection or a constant. Its image contains $D$,
so $P_N(D)=D$. Taking either order of limits in this identity gives
a fixed point of the composition with thresholds $p_k,q_k$. If two
distinct numbers $\alpha<\beta$ were fixed for all $N$, no such
composition could be constant. Both points would then belong to
every interval $[p_k,q_k]$, giving
\[
             \sup_k p_k\le\alpha<\beta\le\inf_k q_k
\]
contrary to \eqref{cross}.

\subsection{Scope and reproduction}
Revision \href{\proofsrc/verify.sh}{\texttt{9236081274b4}} uses
Lean~4.35.0 and Mathlib \texttt{56a005855ea1}. The
\href{\proofsrc/verification/audit.log}{axiom report} lists only
propositional extensionality, classical choice and quotient soundness
for the library theorems. The repository includes the
\href{\proofsrc/verification/replay.log}{kernel replay},
\href{\proofsrc/verification/nanoda.log}{Nanoda report} and
\href{\proofsrc/verification/Compared.lean}{checks of the public statements}.
The estimates of Section~\ref{finite} and Corollaries~\ref{equiv}
and~\ref{cut} have written proofs only.

After the \href{\proofsrc/VERIFICATION.md}{library checks}, audit the
public statements from the project root.
\par\smallskip\noindent\hspace*{\parindent}\texttt{lake build Solution}\\
\hspace*{\parindent}\texttt{lake env lean verification/Compared.lean}\par
\Needspace{6\baselineskip}
\medskip\noindent\textbf{Contributions and provenance.}
I initiated the project and compared the main theorem statements
with their Lean formalizations. ChatGPT (OpenAI) developed the proofs,
wrote the manuscript and formalized Theorem~A in Lean~4. Codex (OpenAI)
revised the paper and proved the estimates in Section~2.3.
Claude Opus~5.6 (Anthropic) prepared the standalone Lean statements
and audited the formalization.

\end{document}